\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=28mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The Asymptotic Order of the Number of Distinct Multinomial Coefficients},pdfauthor={Giovanni Rossi}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Pp}{\mathbb P}
\newcommand{\V}{\mathcal V}
\newcommand{\U}{\mathcal U}
\title{The Asymptotic Order of the Number of Distinct Multinomial Coefficients}
\author{Giovanni Rossi}
\date{7 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $M(n)$ be the number of distinct multinomial coefficients with upper entry $n$, with no restriction on the number of lower entries. We prove that $\log M(n)=\Theta(\sqrt{n/\log n})$. The upper bound follows by counting nonincreasing prime-valuation signatures of factorial products subject to a total-weight constraint. We give two counting arguments, one based on partition diagrams and the other adapting the dyadic method of Erd\H{o}s and Graham. Together with an elementary prime-subset lower bound related to the prime-partition construction of Andrews, Knopfmacher and Zimmermann, this determines the logarithmic growth order and disproves their Conjectures 14, 15 and 18; the inequality in their Conjecture 17 holds for all sufficiently large $n$. We also establish the same logarithmic growth order for the number of distinct vertex counts of permutohedral faces at fixed dimension in the stable range. Applications to fixed-rate Variant I permutation source codes determine the logarithmic growth order of the number and average density of attainable rates, including the number of rate points for a fixed number of concentric subcodes. The two-sided order estimates require only elementary prime-counting bounds; none of the asymptotic conclusions relies on computation.
\end{abstract}

\section{Introduction}
For a nonnegative integer $n$, let
\[
 M(n)=\left|\left\{\frac{n!}{\prod_{i=1}^k b_i!}:
 (b_1,\ldots,b_k)\vdash n\right\}\right|,
\]
where $\vdash n$ denotes an integer partition of $n$ into positive parts; the empty partition is admitted for $n=0$. Since the numerator is fixed, $M(n)=|\U_n|$, where
\[
 \U_n=\left\{\prod_i b_i!:(b_i)\vdash n\right\}.
\]
Thus we count factorial products, not their representations. The sequence $M(n)$ is OEIS A070289 \cite{oeis}.

Andrews, Knopfmacher and Zimmermann (AKZ) \cite{akz} established the comparison $p_{\Pp}(n)\le M(n)\le p(n)$, where $p_{\Pp}(n)$ counts partitions into primes and $p(n)$ is the ordinary partition function. Their upper bound $M(n)\le p(n)-p(n-7)$ for $n\ge7$, together with the Hardy--Ramanujan asymptotic \cite{hr}, gives $M(n)/p(n)\to0$ (cf.\ \cite[Theorem~8]{akz}). These comparisons do not determine the logarithmic growth order. In Section 8 of their paper, they conjectured a positive limit of $\log M(n)/\sqrt n$ (Conjecture 15), and proposed the value $\pi\sqrt2/3$ (Conjecture 18). Their Conjectures 14 and 17 concern lower and upper comparisons with restricted partition functions.

The main result of this paper is the following.
\begin{theorem}\label{thm:main}
As $n\to\infty$,
\[
 \log M(n)=\Theta\!\left(\sqrt{\frac{n}{\log n}}\right).
\]
In particular, $\log M(n)/\sqrt n\to0$.
\end{theorem}
We also study the rank-constrained spectrum
\[
 \V_r=\left\{\prod_i(\lambda_i+1)!:\lambda\vdash r\right\},
 \qquad v(r)=|\V_r|.
\]
For $r=0$ this is the singleton set $\{1\}$. This spectrum arises from the number of vertices of faces of the permutohedron, as explained in Section~\ref{sec:rank}.

\begin{theorem}\label{thm:rank}
As $r\to\infty$,
\[
 \log v(r)=\Theta\!\left(\sqrt{\frac{r}{\log r}}\right).
\]
\end{theorem}

Prime valuations already occur in the graded algebraic formulation of AKZ \cite[Section 3]{akz}. A closely related counting method is due to Erd\H{o}s and Graham \cite[Theorem 1]{eg}, who considered products of \emph{distinct} factorials with bounded arguments. Their constraint differs from the fixed-sum constraint here. We use the sum of the arguments (or of their decrements) to obtain a prime-dependent exponent bound, and count the resulting decreasing signatures. The argument does not require the prime number theorem. We first give a partition-diagram proof and then an alternative dyadic proof. The consequences for the AKZ conjectures are recorded explicitly in Section~\ref{sec:conj}. The geometric interpretation is developed in Section~\ref{sec:rank}.

The same multinomial spectrum occurs in permutation source coding. Nguyen, Varshney and Goyal \cite[Appendix B]{ngv} studied the number and average density of attainable fixed rates, and the corresponding sumset problem for concentric codes. Huber \cite{huber} subsequently investigated Sidon subsets and pair-sum multiplicities in the multinomial spectrum. Section~\ref{sec:coding} applies Theorem~\ref{thm:main} to the rate-enumeration problems of \cite{ngv}.

\section{Counting monotone prime-valuation signatures}\label{sec:count}
All logarithms are natural. Write $\nu_p(D)$ for the exponent of the prime $p$ in a positive integer $D$. Legendre's formula gives
\begin{equation}\label{eq:legendre}
 \nu_p(b!)=\sum_{j\ge1}\left\lfloor\frac{b}{p^j}\right\rfloor
 =\frac{b-s_p(b)}{p-1}\le\frac{b-1}{p-1},
\end{equation}
where $s_p(b)$ is the sum of the base-$p$ digits of $b\ge1$. The sum of floors is nonincreasing as $p$ increases. Hence, if $D=\prod_i b_i!$ and $R=\sum_i(b_i-1)$, its signature satisfies
\begin{equation}\label{eq:cap}
 0\le \nu_p(D)\le \frac{R}{p-1},\qquad
 \nu_2(D)\ge\nu_3(D)\ge\nu_5(D)\ge\cdots.
\end{equation}
We always apply monotonicity to the factorial product, not to the multinomial coefficient $n!/D$.

\begin{lemma}[Partition diagrams]\label{lem:diagram}
For $A\ge1$, let $N(A)$ be the number of weakly decreasing sequences $u_1,u_2,\ldots$ of nonnegative integers with finite support satisfying $iu_i\le A$ for every $i\ge1$. Then
\[
 \log N(A)=O(\sqrt A),
\]
with an absolute implicit constant.
\end{lemma}
\begin{proof}
Put $d=\lceil\sqrt A\rceil$. Regard the sequence as a partition diagram consisting of cells $(i,j)$ with $1\le j\le u_i$. Cut after the first $d$ rows. The top has at most $d$ rows and the tail has width at most $d$, since $u_{d+1}\le A/(d+1)\le d$. Transpose the tail. Each of the two resulting partitions has at most $d$ rows and every cell satisfies the product constraint $ij\le A$: deleting the first $d$ rows only decreases the first coordinate, and transposition preserves the product. The two partitions together determine the original sequence.

For either partition, write its row lengths as $a_1\ge\cdots\ge a_d\ge0$, with zero padding, and put $a_{d+1}=0$, $z_i=a_i-a_{i+1}$. These differences are nonnegative integers and determine the partition. Summation by parts gives
\[
 \sum_{i=1}^d i^2z_i=\sum_{i=1}^d(2i-1)a_i\le2Ad\le2d^3.
\]
The number of possible difference vectors is at most
\begin{align*}
 e^{2d}\sum_{z_1,\ldots,z_d\ge0}
       \exp\left(-\sum_{i=1}^d\frac{i^2z_i}{d^2}\right)
 &=e^{2d}\prod_{i=1}^d(1-e^{-(i/d)^2})^{-1}\\
 &\le e^{2d}(1-e^{-1})^{-d}\frac{d^{2d}}{(d!)^2}.
\end{align*}
Indeed each feasible vector has weight at least $e^{-2d}$; the sum is over integer vectors; and $1-e^{-t}\ge(1-e^{-1})t$ for $0\le t\le1$ by concavity. Since $\log d!\ge d\log d-d+1$, the logarithm of the last bound is $O(d)$. Taking the square for the two pieces gives the result.
\end{proof}

\begin{lemma}[Prime-signature envelope]\label{lem:signature}
For $R\ge3$, let $\mathcal E(R)$ be the set of positive integers $D$ such that their prime exponents are nonincreasing with the primes and $\nu_p(D)\le R/(p-1)$ for every prime $p$. Then
\[
 \log|\mathcal E(R)|=O\!\left(\sqrt{\frac{R}{\log R}}\right).
\]
\end{lemma}
\begin{proof}
The exponents vanish at primes $p>R+1$. The primes $p\le R^{1/4}$ contribute at most $(\lfloor R\rfloor+1)^{\lfloor R^{1/4}\rfloor}$ choices; its logarithm is $o(\sqrt{R/\log R})$.

Index the remaining primes increasingly as $q_1,q_2,\ldots$. By the classical Chebyshev bound $\pi(x)=O(x/\log x)$, with an absolute constant $C$,
\[
 i\le\pi(q_i)\le C\frac{q_i}{\log q_i}.
\]
Thus, for $u_i=\nu_{q_i}(D)$,
\[
 iu_i\le C\frac{q_i}{\log q_i}\frac{R}{q_i-1}
 \le 8C\frac{R}{\log R},
\]
using $q_i>R^{1/4}$ and $q_i/(q_i-1)\le2$. The remaining signature is decreasing with finite support, so Lemma~\ref{lem:diagram} applies with $A=8CR/\log R$ (increasing the constant if necessary). Multiply the two counts and use unique prime factorization.
\end{proof}

\section{An alternative dyadic counting argument}
Erd\H{o}s and Graham \cite[pp.~338--339]{eg} used monotone valuations and dyadic prime intervals to count products $\prod_{a\in S}a!$ with $S\subseteq\{1,\ldots,N\}$. The logarithm of their count is asymptotic to $N\log\log N/\log N$. The two product sets under consideration are different: for instance, $2^{\lfloor n/2\rfloor}\in\U_n$ cannot arise from distinct factorial arguments when $n\ge4$. For their problem the sum of the selected arguments can be of order $N^2$, whereas our bound \eqref{eq:cap} is controlled by a linear weight. Here is an alternative proof of Lemma~\ref{lem:signature} with that sharper envelope.

Put $X=\sqrt{R\log R}$ and $Y=\sqrt{R/\log R}$, and exclude primes up to $R^{1/4}$ as above. In the interval $[t,2t)$, $t=2^jX$, retain only primes $R^{1/4}<p\le R+1$. Empty intervals are discarded. For any nonempty interval, $2t>R^{1/4}$, and Chebyshev's bound gives the number $m_j$ of retained primes as
\[
 m_j\le\pi(2t)\le C\frac{2t}{\log(2t)}\le 8C\,2^jY.
\]
For sufficiently large $R$, nonempty intervals have $t>2$, and their integer exponents are at most $B_j=\lfloor 2R/t\rfloor\le 2\cdot2^{-j}Y$. A weakly decreasing tuple of length $m_j$ with entries in $\{0,\ldots,B_j\}$ has $\binom{m_j+B_j}{m_j}$ possible values, by counting multiplicities of its entries. Dropping restrictions between intervals gives an upper bound.

If $m,B>0$, then
\[
 \log\binom{m+B}{m}\le m\bigl(1+\log(1+B/m)\bigr).
\]
The expression on the right is increasing in both arguments (the derivative in $m$ is $1+\log(1+B/m)-B/(m+B)>0$). Substituting the bounds on $m_j,B_j$ for $j\le0$, and using binomial symmetry for $j\ge0$, yields
\[
 \log\binom{m_j+B_j}{m_j}
 =\begin{cases}
 O(Y2^j(1+|j|)), & j\le0,\\
 O(Y2^{-j}(1+j)), & j\ge0.
 \end{cases}
\]
These bounds are uniform, and the logarithm is zero when either integer parameter is zero. Summing the convergent geometric series over all integer $j$ gives $O(Y)$. Together with the small-prime count, this proves Lemma~\ref{lem:signature} again. The scale $X$ balances the number of primes in a band against the exponent cap; it is the total-weight constraint that determines this balance.

\section{Asymptotic bounds for distinct multinomial coefficients}\label{sec:bounds}
For $D\in\U_n$, the budget $R=\sum_i(b_i-1)$ is at most $n$, and \eqref{eq:cap} puts $D$ in $\mathcal E(n)$. For $D\in\V_r$, that budget equals $r$; hence $D\in\mathcal E(r)$. Lemma~\ref{lem:signature} gives the two asserted upper bounds directly.

For completeness, both lower bounds follow from the same elementary construction. We use $\pi(x)\asymp x/\log x$ (Chebyshev's estimates). Let $L$ be a large integer and set $x=\eta\sqrt{L\log L}$, where $\eta>0$ is an absolute constant sufficiently small that $x\pi(x)\le L$ for all large $L$. For every subset $S$ of the odd primes up to $x$, form the product $\prod_{p\in S}p!$. For the fixed-size spectrum, pad its arguments with singletons to total size $L$. For the rank spectrum, use each $p$ as a block of rank contribution $p-1$ and pad with doubletons to total rank $L$; the resulting product is
\[
 2^{L-\sum_{p\in S}(p-1)}\prod_{p\in S}p!.
\]
In either construction, two distinct subsets yield distinct products: take the largest prime $q$ in their symmetric difference. Larger factorial factors cancel, smaller factorials contribute no $q$-valuation, and padding does not affect the exponent at the odd prime $q$. The two exponents differ by one. There are $2^{\pi(x)-1}$ subsets, so both counts have logarithm $\gg\sqrt{L/\log L}$. This proves Theorems~\ref{thm:main} and \ref{thm:rank}.

\begin{remark}[Prime-partition lower constants]\label{rem:constant}
AKZ's Theorem 1 and Lemma 2 give $M(n)\ge p_{\Pp}(n)$, since products of factorials of prime parts distinguish their multiplicities by the largest differing prime. For the rank spectrum there is also an injection from prime partitions of $r$: replace a prime partition with $\ell$ parts by the same prime block sizes and append $\ell$ doubletons. Odd-prime valuations recover all odd-prime multiplicities, after which the sum $r$ determines the multiplicity of the prime 2 in the original partition. Hence $v(r)\ge p_{\Pp}(r)$. Using the logarithmic asymptotic quoted by AKZ in equation (16), attributed to Kerawala \cite{kerawala},
\[
 \log p_{\Pp}(L)\sim\frac{2\pi}{\sqrt3}\sqrt{\frac{L}{\log L}},
\]
we obtain a lower bound $2\pi/\sqrt3$ on the scaled logarithmic liminf for each spectrum. This sharper numerical statement is not needed for the two-sided order estimates.
\end{remark}

\section{Resolution of the AKZ conjectures}\label{sec:conj}
Following AKZ \cite[Section 8]{akz}, write $p^*(n)$ for the number of partitions into parts that are at most six or divisible by three, and $p^\#(n)$ for the analogous function with seven instead of six.
\begin{corollary}\label{cor:akz}
The following limits hold:
\[
 \lim_{n\to\infty}\frac{M(n)}{p^*(n)}
 =\lim_{n\to\infty}\frac{M(n)}{p^\#(n)}=0,
 \qquad
 \lim_{n\to\infty}\frac{\log M(n)}{\sqrt n}=0.
\]
Consequently, the inequality in AKZ Conjecture 14 fails for all sufficiently large $n$; Conjectures 15 and 18 are false; and the inequality proposed in Conjecture 17 holds for all sufficiently large $n$.
\end{corollary}
\begin{proof}
Multiplying all parts of an ordinary partition of $\lfloor n/3\rfloor$ by three and adjoining $n\bmod 3$ singleton parts gives an injection into the partitions counted by $p^*(n)$. Thus
\[
 p^\#(n)\ge p^*(n)\ge p(\lfloor n/3\rfloor).
\]
By the Hardy--Ramanujan partition asymptotic \cite{hr},
\[
 \log p(\lfloor n/3\rfloor)\sim\frac{\pi\sqrt2}{3}\sqrt n.
\]
Theorem~\ref{thm:main} now yields
\[
 \log\frac{M(n)}{p^*(n)}\le
 -\left(\frac{\pi\sqrt2}{3}+o(1)\right)\sqrt n,
\]
which implies the first two limits. The last follows directly from $0\le\log M(n)=O(\sqrt{n/\log n})$.

Conjecture 14 asserts $M(n)\ge p^*(n)$ for all $n\ge0$. Conjecture 15 requires a positive limit of $\log M(n)/\sqrt n$, and Conjecture 18 specifies the value $\pi\sqrt2/3$. Conjecture 17 asserts $M(n)\le p^\#(n)$ for all $n\ge0$. The stated verdicts follow. The universal quantifier in Conjecture 17 is not settled by these asymptotic arguments.
\end{proof}
For clarity, the disproof of Conjecture 18 follows from the same zero limit as the disproof of Conjecture 15. AKZ motivate Conjecture 18 by combining Conjectures 14 and 17. The remaining assertions of their fixed-arity Conjecture 16 are discussed in Section~\ref{sec:open}.

\section{Rank-stratified spectra of permutohedral faces}\label{sec:rank}
A nonempty face of the ordinary permutohedron on $n$ labels corresponds to an ordered set partition $(B_1|\cdots|B_k)$ of the labels. Its dimension is $r=n-k=\sum_i(|B_i|-1)$, and its vertex set consists of permutations obtained by independently ordering the labels inside each block. Hence its number of vertices is $V=\prod_i |B_i|!$. Omitting the zero increments from $(|B_i|-1)_i$ gives an integer partition of $r$. If $n\ge2r$, then $k=n-r\ge r$ and every integer partition of $r$ can be padded to $k$ increments with zeros; the corresponding block sizes sum to $n$. The distinct vertex counts at dimension $r$ are therefore precisely $\V_r$, independent of $n$ in that range.

Theorem~\ref{thm:rank} shows that the number of distinct vertex counts is exponentially smaller than the number of integer-partition profiles $p(r)$ on the $\sqrt r$ logarithmic scale. Specifically,
\[
 \frac{\log v(r)}{\log p(r)}\longrightarrow0,
 \qquad
 \log\frac{v(r)}{p(r)}=-\pi\sqrt{2r/3}+o(\sqrt r).
\]
This is arithmetic compression beyond the loss of labels and block ordering. The rank and size spectra remain different: for instance, adjoining an increment 1 gives $2\V_r\subseteq\V_{r+1}$, whereas singleton padding gives $\U_n\subseteq\U_{n+1}$. The elementary transfer bound is $M(n)\le\sum_{r=0}^{n-1}v(r)\le n v(n-1)$ for $n\ge1$. In the proof above, however, both upper bounds were obtained directly from the common signature envelope.

\section{Applications to permutation source coding}\label{sec:coding}
We use the fixed-rate Variant I model of Nguyen, Varshney and Goyal \cite[Sections II-B and III-A, Appendix B]{ngv}. All rate expressions below use logarithms to base two; asymptotic logarithms of counts and densities remain natural. Denote the set of distinct multinomial coefficients by
\[
 \mathcal M_n=\left\{\frac{n!}{\prod_i b_i!}:(b_i)\vdash n\right\},
 \qquad |\mathcal M_n|=M(n).
\]

\subsection{Cardinality of the ordinary rate spectrum}
An initial codeword of length $n$ has $k$ distinct real levels with positive multiplicities $b_1,\ldots,b_k$ summing to $n$. Its orbit under coordinate permutations is a codebook of cardinality $n!/\prod_i b_i!$ (\cite[Eq.~(3)]{ngv}). For fixed-rate coding without entropy coding, the nominal per-letter rate is the base-two logarithm of the cardinality divided by $n$. As every multiplicity profile can be realized by choosing distinct real levels, the set of attainable nominal rates is
\[
 \mathcal R_n=\{n^{-1}\log_2 m:m\in\mathcal M_n\}.
\]

\begin{corollary}\label{cor:rates}
For ordinary Variant I permutation source codes,
\[
 \log|\mathcal R_n|=\Theta\!\left(\sqrt{\frac n{\log n}}\right)
 \qquad(n\to\infty).
\]
\end{corollary}
\begin{proof}
The logarithm is injective, so $|\mathcal R_n|=M(n)$. Apply Theorem~\ref{thm:main}.
\end{proof}
In particular, this determines the logarithmic growth order in the rate-count problem posed in \cite[Appendix B]{ngv}. It concerns nominal rates, not rates rounded to integral bit lengths or a count of rate--distortion optimal codes.

\subsection{Asymptotic density of attainable rates}
The ordinary rate spectrum lies in the interval $[0,n^{-1}\log_2(n!)]$, with both endpoints attained. For $n\ge2$, its average point density, in the sense of the count divided by the interval length, is
\[
 \delta(n)=\frac{nM(n)}{\log_2(n!)}.
\]
\begin{corollary}\label{cor:density}
As $n\to\infty$,
\[
 \delta(n)\sim\frac{M(n)}{\log_2 n},\qquad
 \log\delta(n)=\Theta\!\left(\sqrt{\frac n{\log n}}\right).
\]
\end{corollary}
\begin{proof}
Stirling's formula gives $n^{-1}\log_2(n!)\sim\log_2 n$. Taking logarithms gives
$\log\delta(n)=\log M(n)-\log\log n+O(1)$, and the result follows from Theorem~\ref{thm:main}.
\end{proof}
The same asymptotic conclusions hold if one counts the $M(n)-1$ consecutive intervals instead of the $M(n)$ rate points. The divergence of the average density was established in \cite[Appendix B]{ngv}. The proof of Proposition~3 in \cite[Appendix~B]{ngv} gives the maximum consecutive rate gap $n^{-1}\log_2 n$ for ordinary codes with $n\ge2$. Our average-density estimate neither improves that maximum-gap result nor implies uniform distribution of the rates.

\subsection{Concentric permutation codes and multinomial sumsets}
For $J\ge1$, we consider Variant~I concentric permutation codebooks formed from exactly $J$ distinct permutation orbits. Their cardinalities add; the nominal fixed rate is $n^{-1}\log_2(m_1+\cdots+m_J)$, as in \cite[Eq.~(11)]{ngv}. Conversely, any $J$-tuple of multinomial cardinalities can be realized by choosing the corresponding initial codewords with distinct real levels within each multiplicity profile and distinct Euclidean norms across the $J$ codewords. For example, take nonzero initial vectors and scale each by a positive constant to achieve different norms. Permutations preserve norms and positive scaling preserves multiplicities, so the resulting orbits are disjoint. Repeated cardinalities are allowed.

Thus the number of distinct nominal rates with exactly $J$ distinct orbits of possibly different compositions is
\[
 N_J(n)=|J\mathcal M_n|,\qquad
 J\mathcal M_n=\{m_1+\cdots+m_J:m_j\in\mathcal M_n\},
\]
where $J\mathcal M_n$ denotes a sumset, not scalar multiplication. This is the enumeration considered in \cite[Appendix B]{ngv}.

\begin{corollary}\label{cor:sumsets}
For all positive integers $n,J$, in the model of exactly $J$ distinct orbits,
\[
 JM(n)-J+1\le N_J(n)\le\binom{M(n)+J-1}{J}.
\]
For every fixed positive integer $J$, as $n\to\infty$,
\[
 \log N_J(n)=\Theta\!\left(\sqrt{\frac n{\log n}}\right),
\]
where the implicit constants may depend on $J$.
\end{corollary}
\begin{proof}
The upper bound, already recorded in \cite[Appendix B]{ngv}, counts multisets of $J$ summands from $\mathcal M_n$. For finite nonempty sets $A=\{a_1<\cdots<a_s\}$ and $B=\{b_1<\cdots<b_t\}$ of integers, the sums
\[
 a_1+b_1<\cdots<a_s+b_1<a_s+b_2<\cdots<a_s+b_t
\]
show that $|A+B|\ge |A|+|B|-1$. Iterating yields the lower bound. Also $N_J(n)\le M(n)^J$ by counting ordered $J$-tuples, and $N_J(n)\ge M(n)$. Taking logarithms and using Theorem~\ref{thm:main} proves the assertion for fixed $J$.
\end{proof}
For the common-composition restriction of \cite{ngv}, with $J$ fixed, the total cardinality is $Jm$ for some $m\in\mathcal M_n$, so the number of distinct rates is exactly $M(n)$. The unrestricted sumset problem for $J=2$ is also related to Huber's study of pair-sum multiplicities and Sidon subsets \cite{huber}. The present estimates concern the count of distinct sums, rather than their multiplicities or the size of Sidon subsets.

\section{Concluding remarks and open problems}\label{sec:open}
The estimates establish the logarithmic order of growth of the number of distinct multinomial coefficients, give negative answers to AKZ Conjectures 14, 15 and 18, and establish the eventual validity of the inequality in Conjecture 17. They also determine the logarithmic growth order for the stable rank-stratified vertex spectrum of permutohedral faces and yield the three rate-enumeration consequences in Section~\ref{sec:coding}.

We record three questions not settled here.
\begin{enumerate}
\item Does the inequality $M(n)\le p^\#(n)$ hold for every $n\ge0$, as asserted in AKZ Conjecture 17?
\item In AKZ Conjecture 16, let $M_k(n)$ count distinct multinomial coefficients with at most $k$ positive lower entries and $p_k(n)$ count partitions into at most $k$ parts. Define $C_k=\inf_{n\ge1}M_k(n)/p_k(n)$. Is $C_k>0$ for every $k\ge1$, and does $C_{k+1}<C_k$ hold for every $k\ge3$? The remaining assertion $C_k\to0$ already follows from AKZ's Theorem 8, since
\[
 0\le C_k\le \frac{M_k(k)}{p_k(k)}=\frac{M(k)}{p(k)}\longrightarrow0.
\]
\item What is the asymptotic distribution of the distinct attainable ordinary rates, normalized to the unit interval? For $n\ge2$, define the probability measure
\[
 \eta_n=\frac{1}{M(n)}\sum_{m\in\mathcal M_n}
 \delta_{\log m/\log(n!)}.
\]
Here $\delta_x$ is a unit point mass at $x$. Does $\eta_n$ converge weakly, and if so, to which probability measure on $[0,1]$? The cardinality and average-density estimates do not determine the answer.
\end{enumerate}
The present results determine the logarithmic growth order, not an asymptotic equivalence with an exact leading constant.

\subsection*{Reproducibility}
Exact finite enumerations were used as consistency checks during the investigation. The recurrences
\[
 \U_n=\bigcup_{a=1}^n a!\U_{n-a},\qquad
 \V_r=\bigcup_{a=1}^r(a+1)!\V_{r-a}
\]
start at $\U_0=\V_0=\{1\}$. An internal computational audit compared product enumeration with direct integer-partition enumeration and independent packed prime-exponent enumeration; it matched the original AKZ table and the initial values of OEIS A070289. Direct integer-partition and sumset enumeration also reproduced all 32 entries of Table I in the arXiv version of \cite{ngv}, for $2\le n\le9$ and $1\le J\le4$. These finite checks are not used in any proof. The accompanying reproducibility dataset (version~1.0) is identified by the Zenodo DOI \href{https://doi.org/10.5281/zenodo.24958391}{10.5281/zenodo.24958391} \cite{dataset}.

\section*{Acknowledgments and AI-use declaration}
ChatGPT (OpenAI) is gratefully acknowledged for its role as a mathematical interlocutor throughout the investigation, and for assistance in mathematical exploration, the development and critical examination of candidate proofs, computation and writing. Codex (OpenAI) is gratefully acknowledged for computational implementation, exact computational verification, and contributions to selected proof steps, including the partition-diagram counting argument. The author originated the research idea, directed the investigation, critically assessed its successive developments and determined which investigative paths to pursue. The author retains full responsibility for the scientific content of the work and for any remaining errors. Internal proof audits do not constitute independent human peer review.

The investigation and preparation of this manuscript used substantial generative AI assistance, including primarily AI-generated draft text, mathematical derivations, proof auditing and bibliographical searches. No AI system is listed as an author. Bibliographical searches have not established historical priority for the fixed-sum estimate; no assertion of first discovery is made.

\end{document}